\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Information bounds for Gaussian sensors]{Sharp information bounds for correlated Gaussian sensors under anisotropic power budgets}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\subjclass[2020]{Primary 94A17, 62K05; Secondary 62B10, 90C22}
\keywords{Mutual information, sensor selection, experimental design, correlated Gaussian noise, submodularity ratio, channel enhancement}
\hypersetup{pdftitle={Sharp information bounds for correlated Gaussian sensors under anisotropic power budgets},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
Given correlated Gaussian sensors, how much information can the whole array yield beyond a weighted sum of the information in its subarrays? For arbitrary finite-power signals we characterize the admissible weights by one matrix inequality. The result allows overlapping groups, nonlinear responses and conditioning on previously observed sensors. Under a covariance budget we give the least additive correction for every weight vector. A Gaussian attains it, and every first-order stationary covariance for the constrained maximization is globally optimal. We give upper and lower certificates at any trial point and a projected ascent algorithm with global error $O(1/n)$ after $n$ steps. For independently varying power caps along fixed axes we determine the optimal correction up to bounded additive error by a nested family of subspace rank tests. The error is uniform in all ratios of the caps.
\end{abstract}
\maketitle

\section{The comparison cone}

Let $X\in\R^d$ have finite second moment. For a real matrix $H$ with $d$ columns let
\[
 J_H(X\mid U)=I(X;HX+Z\mid U),
\]
with independent standard Gaussian noise of the output dimension. Here $U$ is arbitrary side information on a standard Borel space and all information is in nats. The identity channel matrix is denoted by $I$. Use any finite list of contractions $H_i$ and weights $a_i\ge0$.

\begin{theorem}\label{cone}
The inequality
\[
 J_I(X\mid U)\le\sum_i a_i J_{H_i}(X\mid U)
\]
holds for every $(X,U)$ if and only if
\begin{equation}\label{test}
                 \sum_i a_i H_i^t H_i\succeq I .
\end{equation}
For fixed initial weights the least common multiplier is the reciprocal of the smallest eigenvalue of the sum, with $1/0=+\infty$.
\end{theorem}
\begin{proof}
First fix the law of $X$. At signal-to-noise ratio $s$ let $M_H(s)$ be the mean error covariance for estimating $X$ from $\sqrt s HX+Z$. One can generate the latter observation from $\sqrt s X+Z'$ by applying $H$ and adding independent noise of covariance $I-HH^t$. Thus $M_H(s)\succeq M_I(s)$ by the projection property of conditional expectation. The vector I--MMSE identity \cite{GSV,PV} gives
\[
 2\sum_i a_i J_{H_i}(X)=
 \int_0^1\sum_i a_i\tr(H_i^t H_i M_{H_i}(s))\,ds
 \ge \int_0^1\tr M_I(s)\,ds .
\]
The last integral is $2J_I(X)$. Integrate over the conditional law given $U$. Conversely, take constant $U$ and $X=\sqrt{s}\,vG$, with $G$ a scalar standard Gaussian. The derivative of $2J_H$ at zero is $\|Hv\|^2$, proving necessity in every direction.
\end{proof}

Experimental design bounds for a fixed linear Gaussian model include the generalized eigenvalue bounds of Jagalur-Mohan and Marzouk \cite{JM}. Here the optimizing prior and sensor maps may vary. This gives a sharp noise-only guarantee. Theorem~\ref{budget} addresses the different question arising when \eqref{test} fails. Its proof uses the enhancement method of Liu and Viswanath \cite{LV} and the Gaussian entropy comparison underlying Brascamp--Lieb inequalities \cite{LCCV}. We include the argument to obtain a certificate usable at any trial covariance.

\section{Conditioning and groups}

Suppose $Y_j=g_j(\Theta)+\varepsilon_j$, where the stacked signal is square integrable and $\varepsilon$ is independent Gaussian noise of positive definite covariance $\Gamma$. Let $O$ denote the observed coordinates, $B$ all remaining coordinates, and let $P_i$ select a group from $B$. Put
\[
 D=\Gamma_{BO}\Gamma_{OO}^{-1},\quad
 R=\Gamma_{BB}-D\Gamma_{OB},\quad R_i=P_i RP_i^t .
\]
For empty $O$ omit the terms containing $D$.

\begin{corollary}\label{sensors}
Uniformly in the signal law and responses,
\[
 I(\Theta;Y_B\mid Y_O)\le\sum_i a_i I(\Theta;P_iY_B\mid Y_O)
 \quad\Longleftrightarrow\quad
 R^{-1}\preceq\sum_i a_i P_i^t R_i^{-1}P_i .
\]
For disjoint groups partitioning $B$, the right side of the matrix comparison is block diagonal. For a partition with unit weights the best uniform lower bound for the ratio of the sum of gains to the joint gain is
\[
 \lambda_{\min}(R_{\rm diag}^{-1/2} R R_{\rm diag}^{-1/2}),
 \qquad R_{\rm diag}=\diag(R_i).
\]
\end{corollary}
\begin{proof}
Subtract $DY_O$ from $Y_B$. The new noise is independent of $(\Theta,Y_O)$ with covariance $R$. Whitening the whole and then separately whitening each group gives
\[
 X=R^{-1/2}(g_B-Dg_O),\qquad H_i=R_i^{-1/2}P_iR^{1/2}.
\]
Each $H_iH_i^t=I$, and conditional on $X,Y_O$ the observations are independent of $\Theta$. Apply Theorem~\ref{cone}. All rank-one tests are realized by taking $g_O=0$ and $g_B=R^{1/2}X$. The last assertion follows by interchanging the factors of a square Gram product.
\end{proof}

In particular, minimizing the weighted bound for given group gains is a semidefinite program. In a pair of scalar sensors with residual correlation $\rho$, the sharp sum-to-joint lower bound is $1-|\rho|$. Taking a minimum over eligible disjoint pairs of sets $(O,B)$ with singleton groups gives the sharp uniform submodularity ratio on that family. Unused coordinates can be discarded before taking the Schur complement.

\section{The optimal additive correction}

For a symmetric $K\succeq0$ put
\[
 F_H(K)=\tfrac12\log\det(I+HKH^t),\qquad
 C_H(K)=H^t(I+HKH^t)^{-1}H .
\]
Write $f=F_I-\sum_i a_i F_{H_i}$ and $T(K)=\sum_i a_i C_{H_i}(K)$.

\begin{theorem}\label{budget}
For $S\succeq0$,
\begin{equation}\label{max}
 \sup_{\E\Cov(X\mid U)\preceq S}
 \Big\{J_I(X\mid U)-\sum_i a_i J_{H_i}(X\mid U)\Big\}
 =\max_{0\preceq K\preceq S} f(K).
\end{equation}
A centered Gaussian with constant side information attains the supremum. Every feasible $K$ satisfying
\[
 \tr[(C_I(K)-T(K))(K'-K)]\le0\quad (0\preceq K'\preceq S)
\]
attains the maximum.
\end{theorem}

The next bound separates the numerical search from its justification. It uses any invertible $L$ with $L^tL\succeq I$, a trial $0\preceq K\preceq S$ and $0\le\lambda\le1$ such that
\[
                 M=C_L(K)-\lambda T(K)\succeq0.
\]
One may decrease $\lambda$ until this holds.

\begin{proposition}\label{certificate}
The supremum in \eqref{max} belongs to the interval
\[
 \left[f(K),\
 F_L(K)-\lambda\sum_i a_i F_{H_i}(K)
       +\tfrac12\tr[M(S-K)]\right].
\]
\end{proposition}

\begin{lemma}\label{entropy}
Suppose $V_i=B_i V+W_i$, where $B_i B_i^t\preceq I$ and $W_i$ is independent centered Gaussian noise with covariance $I-B_iB_i^t$. If $\sum_i c_i B_i^tB_i\preceq I$, $c_i\ge0$, then for standard Gaussian references $\gamma$ in the respective dimensions,
\[
                  \sum_i c_i D(V_i\Vert\gamma)\le D(V\Vert\gamma).
\]
\end{lemma}
\begin{proof}
Run the Ornstein--Uhlenbeck flow $V(t)=e^{-t}V+(1-e^{-2t})^{1/2}G$ with independent standard $G$. Its images have the corresponding output flows in law. For $t>0$ the relative score of the output at $y$ is
$\E[B_i\nabla\log(dP_{V(t)}/d\gamma)(V(t))\mid V_i(t)=y]$.
Indeed under the reference Gaussian joint law the input conditioned on the output is $B_i^t y+(I-B_i^t B_i)^{1/2}G'$. Differentiate the conditional average of the input density relative to the reference. Jensen's inequality and the matrix hypothesis compare the weighted relative Fisher informations. Integrate in $t$, using the Gaussian entropy dissipation identity. For completeness, for smooth bounded densities bounded away from zero this identity follows by differentiating $\int u_t\log u_t\,d\gamma$, using $\partial_t u_t=\Delta u_t-x\cdot\nabla u_t$ and Gaussian integration by parts. The limit at infinity is zero by dominated convergence. General finite entropy follows by truncating the relative density above and below, normalizing, and smoothing by the flow. Input entropies converge by truncation, Jensen and lower semicontinuity, and output lower semicontinuity gives the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{certificate}]
A Gaussian gives the lower bound. For the upper bound, replace the first observation by $LX+Z$ and reduce the penalties by the factor $\lambda$. Both operations increase the objective by degradation and positivity. Center each conditional input. With $V_H=I+HKH^t$, the entropy identity for an input of covariance $P$ reads
\[
 J_H=F_H(K)+\tfrac12\tr[C_H(K)(P-K)]
       -D(HX+Z\Vert N(0,V_H)).
\]
Whiten the enhanced observation and the group observations by their reference covariances. The latter can be simulated from the former with matrices
\[
 B_i=V_{H_i}^{-1/2}H_iL^{-1}V_L^{1/2}.
\]
The unwhitened simulation adds noise of covariance $I-H_i(L^tL)^{-1}H_i^t\succeq0$, and it maps the reference to the group reference. Thus the whitened simulation has the form of Lemma~\ref{entropy}. Its matrix hypothesis with $c_i=\lambda a_i$ is precisely $M\succeq0$ by congruence. The net divergence term is nonpositive. Average and apply the covariance budget.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{budget}]
For $S>0$ let $K$ be any stationary point as stated. The normal cone of the matrix interval gives
\[
 C_I(K)-T(K)=M-N,\qquad M,N\succeq0,\quad
 M(S-K)=NK=0 .
\]
Indeed the stationary inequality says $K$ maximizes the linear functional with that coefficient. Conjugate the variable by $S^{-1/2}$ to obtain the interval $[0,I]$, split the transformed coefficient into positive and negative parts, then undo the congruence. Set $L=(I+N)^{1/2}$. Since $NK=0$, $F_L(K)=F_I(K)$ and $C_L(K)=C_I(K)+N$, as is seen by splitting off the range of $N$. Proposition~\ref{certificate} with $\lambda=1$ has identical endpoints. A global maximizer exists by compactness and is stationary, proving both assertions. For singular $S$ all centered inputs lie in its range almost surely. Restrict the channel matrices to that range and discard the independent pure noise in the identity observation. The zero-dimensional case gives zero.
\end{proof}

\section{Computing the sharp correction}

The maximum in \eqref{max} can be found by ordinary projected ascent. The rate below uses the geodesic log-determinant argument familiar from Brascamp--Lieb optimization \cite{SVY}. The feasible set for the algorithm itself is a matrix interval in Euclidean space.

Restrict to the support of $S$, now of positive dimension $d$. Write
\[
 g(A)=f(S^{1/2}AS^{1/2}),\quad
 L_0=\tfrac12(1+\textstyle\sum_i a_i)\|S\|_{\rm op}^2,\quad
 B=\sqrt d\,(1+\|S\|_{\rm op}).
\]
Given $0\preceq A\preceq I$, clip the eigenvalues of
$A+\nabla g(A)/L_0$ to $[0,1]$ to get $A^+$. Evaluate
\[
 D=\tr[\nabla g(A)(A^+-A)]-\tfrac12 L_0\|A^+-A\|_F^2 .
\]
\begin{theorem}\label{solve}
If $g_*$ is the sharp correction, then for every $0<t\le1$,
\[
 0\le D\le g(A^+)-g(A),\qquad
 g_*-g(A)\le D/t+L_0B^2t .
\]
From any feasible starting point, after $n\ge1$ updates one has
$g_*-g(A_n)\le4L_0 B^2/(n+2)$.
\end{theorem}
\begin{proof}
The derivative of $C_H$ in direction $V$ is $-C_HVC_H$, with $\|C_H\|_{\rm op}\le1$. Thus $\nabla g$ is $L_0$-Lipschitz in Frobenius norm. The quadratic model defining $D$ minorizes the increment and is maximized by the clipping rule. This follows by diagonalizing the tentative step and dropping the off-diagonal entries of a competitor.

Put $Z=I+S^{1/2}AS^{1/2}$ and let $Z_*$ correspond to a maximizer. Consider
\[
 Z_t=Z^{1/2}(Z^{-1/2}Z_* Z^{-1/2})^t Z^{1/2}.
\]
The scalar arithmetic and harmonic mean inequalities applied by functional calculus give
\[
 Z(I+t(Z-I))^{-1}\preceq
 ((1-t)Z^{-1}+tZ_*^{-1})^{-1}\preceq Z_t
 \preceq(1-t)Z+tZ_* .
\]
Hence $Z_t$ is feasible, and $-t(1+\|S\|_{\rm op})S\preceq Z_t-Z\preceq tS$.
The corresponding $A_t$ satisfies $\|A_t-A\|_F\le Bt$.

The function $\log\det Z_t$ is affine. Each
$\log\det(I-HH^t+HZ_tH^t)$ is convex in $t$. Indeed diagonalize the matrix raised to power $t$, and adjoin the columns of $(I-HH^t)^{1/2}$ to the resulting scaled columns. Cauchy--Binet expresses the determinant as a positive sum of exponentials of affine functions. Thus $g(A_t)\ge(1-t)g(A)+tg_*$. The quadratic model at $A_t$ lies within $L_0 B^2t^2$ of this increment by smoothness. Maximizing the model proves the stated bound. For $e_n=g_*-g(A_n)$ it gives $e_{n+1}\le(1-t)e_n+L_0B^2t^2$. Take $t=2/(n+2)$ starting at $n=0$ and use induction.
\end{proof}

\section{A diagnostic for correlated pairs}

Take two unit row sensors with inner product $\rho\in(0,1)$ and both weights one. In the bisector and difference directions their summed information matrix is $\diag(1+\rho,1-\rho)$. With $S=sI$, a rank-one covariance of size $k$ in the difference direction gives
\[
 f(K)=\tfrac12\log(1+k)-\log(1+(1-\rho)k/2).
\]
For $k=\min\{s,2\rho/(1-\rho)\}$ this is the sharp correction. Indeed the derivative matrix $C_I-T$ is diagonal, strictly negative on the bisector for $k<2\rho/(1-\rho)$ and zero there at equality. Its difference entry is nonnegative, and zero if $k<s$. The stationarity test applies. Thus extra available power eventually leaves the worst additive loss unchanged.

\section{Anisotropic budgets and bounded information loss}

Fix the contractions and weights. In fixed orthonormal coordinates write
$I+S=\diag(s_1,\ldots,s_d)$, $s_i\ge1$. The axes are fixed even if their relative powers vary. Write $P(S)$ for the supremum in \eqref{max}. Define
\[
 D(V)=\dim V-\sum_i a_i\dim H_iV,\qquad
 h(E)=\max_{V\subseteq E}D(V).
\]
Let $E_t=\operatorname{span}\{e_j:s_j\ge e^t\}$. The maximum includes zero and is attained since the possible dimension lists are finite. Subspace tests of this type occur in Brascamp--Lieb theory. Maldague \cite{M} obtains the growth exponent of regularized Brascamp--Lieb integrals on expanding cubes. We need a simultaneous estimate for an arbitrary list of caps.

\begin{theorem}\label{caps}
There is a constant $C$ depending only on the channels, weights and coordinate frame such that for all $s_j\ge1$,
\[
 0\le 2P(S)-\int_0^\infty h(E_t)\,dt\le C.
\]
For each ordering of the caps one orthonormal basis, independent of their values, gives a Gaussian covariance realizing at least the lower bound for every such budget.
\end{theorem}
\begin{proof}
The dimension of $H_iV$ is submodular on subspaces since images preserve sums and may enlarge intersections. Thus $D$ is supermodular. Maximizers in $E$ are closed under sums and intersections and have a largest member $V(E)$. If $E\subseteq F$, apply supermodularity to $V(E),V(F)$. Their intersection is feasible in $E$ and their sum in $F$, so the sum must maximize in $F$. Hence $V(E)\subseteq V(F)$.

Let $\Pi_t$ project onto $V(E_t)$. These projections are nested, and
$K=\int_0^\infty e^t\Pi_t\,dt\preceq S$ by comparison with the projections onto $E_t$. A basis adapted to this flag diagonalizes $K$ with entries $e^{u_j}-1$ for some $u_j\ge0$. In particular $\log\det(I+K)=\int\dim V(E_t)\,dt$. For a contraction $H$, discard the terms in $K$ with $u_j>t$. The remaining matrix has norm at most $e^t-1$, while the discarded image has rank at most $\dim HV(E_t)$. By eigenvalue interlacing the number of eigenvalues of $I+HKH^t$ above $e^t$ is at most this rank. Integrating proves the lower estimate.

For the reverse inequality let $I+K=U\diag(z_1,\ldots,z_d)U^t$, $z_1\ge\cdots\ge z_d\ge1$. Write $F_j(U)$ for the span of its first $j$ columns, with $F_0=0$. We use a finite cover of the orthogonal group by neighborhoods of reference frames $U_0$. In each neighborhood require the following two properties.
\begin{enumerate}
\item For each $H_i$, scan the columns of $H_iU_0$ in order and retain each rank increase. The squared volume of the corresponding columns of $H_iU$ is bounded below by a positive constant. This includes the empty list with volume one.
\item For coordinate $E$ with $F_j(U_0)\not\subseteq E$,
$\|\Pi_{E^\perp}U_{1:j}\|_{\rm op}$ is bounded below by a positive constant, where $U_{1:j}$ denotes the first $j$ columns.
\end{enumerate}
Continuity permits both requirements, as there are finitely many tests per frame. Compactness gives one positive lower bound $\eta\le1$ across a finite cover. Choose a neighborhood containing $U$ and use its reference throughout.

For the retained index set $J_i$ in the first test, let $A$ consist of the corresponding columns of $H_iU$. Since $A$ is a contraction,
\[
 \det(I+H_iKH_i^t)
 \ge\det(I+A\diag(z_j-1)_{j\in J_i} A^t)
 \ge \det(A^t A)\prod_{j\in J_i} z_j .
\]
For the last inequality expand in products of $z_j-1$. Every principal minor of $A^tA$ is at least its determinant by the contraction bound and the Schur complement. Put $j(t)=\#\{j:z_j>e^t\}$. Taking logarithms gives
\[
 2f(K)\le \sum_i a_i\log(1/\eta)
              +\int_0^\infty D(F_{j(t)}(U_0))\,dt .
\]
Outside the union of intervals $[\log s_l,\log s_l+2\log(1/\eta)]$, the second test forces $F_{j(t)}(U_0)\subseteq E_t$. Indeed $I+K\preceq I+S$ bounds the squared norm of the projected first $j(t)$ columns by $e^{-t}\max_{e_l\perp E_t}s_l<\eta^2$ when the complement is nonempty. The exceptional intervals have total length at most $2d\log(1/\eta)$ and $D\le d$. This proves the assertion by Theorem~\ref{budget}.
\end{proof}

\begin{corollary}\label{unbounded}
Without a power cap a finite additive correction works for every finite-power law if and only if $\dim V\le\sum_i a_i\dim H_iV$ for every $V$. If at least one nonzero subspace has equality and every positive-weight channel has operator norm strictly less than one, no finite covariance attains the unrestricted supremum when it is finite.
\end{corollary}
\begin{proof}
Take equal caps tending to infinity. For the final claim, let $V$ be critical and $B$ a matrix whose columns are an orthonormal basis of $V$. At any $K$ the derivative of $2f$ in a positive direction $BQB^t$ is
$\tr[Q B^t(C_I(K)-T(K))B]$. Choose $Q=(B^t C_I(K)B)^{-1}$. The identity channel contributes $\dim V$. Each channel contributes, before weighting, the trace of a matrix of rank $\dim H_i V$ with eigenvalues strictly below one. Indeed $C_{H_i}(K)\prec C_I(K)$ since $H_i^tH_i\preceq c I$ for some $0<c<1$ and $C_{H_i}(K)\preceq(c^{-1}I+K)^{-1}$ by inversion and continuity. Criticality makes the derivative strictly positive.
\end{proof}

For scalar row sensors one can calculate each $h(E)$ using intersections of kernels alone. Replace a candidate $V$ by the intersection inside $E$ of all sensor kernels containing $V$. The dimension can only increase and each image dimension is unchanged. Thus a finite enumeration determines every slope as the log caps pass each other. This also distinguishes the cone in Theorem~\ref{cone} from bounded loss. For one row of gain $0<c<1$ and weight one in one dimension, the optimal price increases to $\log(1/c)$.

\section*{Critical flags and the approach to unlimited power}

Suppose the $H_i$ are surjective strict contractions, the $a_i$ are
positive rational numbers and $D(V)\le0$ for all $V$, with
$D(\R^d)=0$.  Corollary~\ref{unbounded} gives a finite unattained
$P_\infty=\sup_s P(sI)$.  A critical subspace has $D(V)=0$.
For a flag of critical subspaces
$0=V_0\subsetneq\cdots\subsetneq V_L=\R^d$ consider the induced maps
\[
 V_j/V_{j-1}\longrightarrow H_i V_j/H_i V_{j-1}.
\]
Call a system simple if its deficit vanishes on the full domain and
is negative on every nonzero proper subspace.  Take $L$ minimal
among flags for which each layer splits as a direct sum of simple
systems with the same weights, allowing a common change of input
basis and separate output bases.  The issue is how many different
power scales are needed when successive layers do not split together.

\begin{slateconjecture}
The shortest such flag determines the saturation exponent, with
\[
 0<\lim_{s\to\infty}s^{1/L}\big(P_\infty-P(sI)\big)<\infty .
\]
\end{slateconjecture}

\begin{slatequestion}
For general rational data in Theorem~\ref{budget} and $S\succ0$,
can one compute a feasible covariance and a certified upper bound
within $\varepsilon$ of its value in time polynomial in the binary
input length and $\log(1/\varepsilon)$?  This asks for bit complexity
uniform over the cap ratios and weight denominators in the geodesic
optimization of Theorem~\ref{solve}.
\end{slatequestion}

\newpage
\begin{slatequestion}
Drop the dimension conditions on $D$ and take strict
contractions satisfying Theorem~\ref{cone}'s matrix test,
replace information about $X$ by information about a latent label $W$.
What is the sharp small-$\varepsilon$ equivalent of
\[
 \sup_{(W,X):\,\|X\|\le\varepsilon\ {\rm a.s.}}
 \left[I(W;X+Z)-\sum_i a_i I(W;H_i X+Z_i)\right]
\]
with independent standard Gaussian noises independent of $(W,X)$?
Is its order $\varepsilon^{2r}$, where $r$ is the first degree for
which $\sum_i a_i(H_i^tH_i)^{\otimes r}$ fails to dominate the
identity on symmetric tensors, even when lower degrees have equality
directions?
\end{slatequestion}


\begin{thebibliography}{9}
\bibitem{GSV} D. Guo, S. Shamai and S. Verd\'u, \emph{Mutual information and minimum mean-square error in Gaussian channels}, IEEE Trans. Inform. Theory 51 (2005), 1261--1282.
\bibitem{JM} J. Jagalur-Mohan and Y. Marzouk, \emph{Batch greedy maximization of non-submodular functions: guarantees and applications to experimental design}, J. Mach. Learn. Res. 22 (2021), no. 252, 1--62.
\bibitem{LCCV} J. Liu, T. A. Courtade, P. Cuff and S. Verd\'u, \emph{A forward-reverse Brascamp--Lieb inequality: entropic duality and Gaussian optimality}, Entropy 20 (2018), 418.
\bibitem{LV} T. Liu and P. Viswanath, \emph{An extremal inequality motivated by multiterminal information-theoretic problems}, IEEE Trans. Inform. Theory 53 (2007), 1839--1851.
\bibitem{PV} D. P. Palomar and S. Verd\'u, \emph{Gradient of mutual information in linear vector Gaussian channels}, IEEE Trans. Inform. Theory 52 (2006), 141--154.
\bibitem{SVY} S. Sra, N. K. Vishnoi and O. Yildiz, \emph{On geodesically convex formulations for the Brascamp--Lieb constant}, LIPIcs 116 (2018), 25:1--25:15.
\bibitem{M} D. Maldague, \emph{Regularized Brascamp--Lieb inequalities and an application}, \href{https://arxiv.org/abs/1904.06450}{arXiv:1904.06450} (2019).
\end{thebibliography}
\end{document}